\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.13in,top=1.04in,bottom=1.04in,headheight=14pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{173D50}
\definecolor{sea}{HTML}{116459}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Binary negative regression does not imply negative association},
 pdfauthor={Jack Koch},pdfsubject={Probability, negative dependence, MSC 60E15},
 pdfkeywords={negative regression, negative association, conditional negative correlation, Lean}]{hyperref}
\newcommand{\pagehead}[1]{\clearpage\section{#1}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\N}{\mathrm{NRD}}

\newcommand{\C}{\mathrm{CNC}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\thispagestyle{plain}
\noindent{\small\color{sea}\textsc{Probability}\quad$\cdot$\quad MSC 60E15\hfill Revised 23 December 2026}\par
\vspace{4pt}\noindent{\color{ink}\rule{\linewidth}{0.7pt}}\par
\vspace{11pt}
\noindent{\color{ink}\fontsize{23}{27}\selectfont\bfseries
Binary negative regression does not\\imply negative association\par}
\vspace{9pt}
\noindent{\large Jack Koch}\hfill{\small\itshape Research note}\par
\vspace{12pt}
\begin{quotation}\small\noindent
\textbf{Abstract.}
We answer a question of Dubhashi and Ranjan by constructing a strictly
positive rational law on fourteen bits with full negative regression
but without negative association. In concurrent work, Swee Hong Chan
showed that conditional negative correlation does not imply negative
association, refuting the strong form of Pemantle's Conjecture~3.
In both Chan's eight-bit example and a different one given here, a single
bit is positively correlated with an increasing event on the remaining
bits, which rules out full negative regression. We couple two seven-bit
blocks so that every such single-bit test passes after every conditioning,
yet two increasing events on disjoint blocks have positive covariance.
More generally, among full-support binary laws, let $c$ and $r$ be the
least dimensions in which negative association can fail under conditional
negative correlation and full negative regression, respectively.
We prove $r=2(c-1)$. Lean verifies the fourteen-bit existence result
for positive real weights.
\end{quotation}

\section{Two questions about negative dependence}
Suppose that on every face of a Boolean cube, raising a fixed bit
can only lower the chance of any increasing event on the remaining bits.
Can learning a more complicated increasing event ever raise the chance
of another such event on disjoint coordinates? We show that it can.

On $Q_n=\{0,1\}^n$ use the coordinatewise order. An event is increasing
if it contains every word above each of its elements. A \emph{face} fixes
any subset of the bits, possibly none. Throughout, positive means positive
at every word.

A law has \emph{full negative regression} (NRD) if for disjoint $I,J$ and increasing $f$,
\[
 \E[f(X_I)\mid X_J=s]\ \ge\ \E[f(X_I)\mid X_J=t]\qquad (s\le t).
\]
It has \emph{negative association} (NA) if
$\Cov(f(X_I),g(X_J))\le0$ for disjoint $I,J$ and increasing $f,g$.
Testing increasing indicators suffices for both definitions, since an
increasing function is a constant plus a nonnegative linear combination of
its upper level indicators.

For positive laws, NRD is equivalent to nonpositive covariance on every
face between a free bit and any increasing event on the other free bits.
Indeed, for $q=\Prob(X_i=1)$ the covariance of $X_i$ with an indicator
is $q(1-q)$ times the difference of its conditional means at one and
zero. Apply this identity on each face, then change the specified bits
one at a time. Restricting the event to a single other bit gives
\emph{conditional negative correlation} (CNC). We write CNA for NA on
every face. In particular $\mathrm{CNA}\Rightarrow\N\Rightarrow\C$.

\medskip
\noindent{\footnotesize\color{ink}\textit{Provenance.} AI agents found the constructions, developed the proofs and drafted the text under the direction of Jack Koch. Section~\ref{sec:verification} specifies the checks and their scope.\par}

\pagehead{Main results and strategy}
Dubhashi and Ranjan proved the implication from NRD to NA for exchangeable
binary laws and asked if the symmetry could be dropped
\cite[Theorem~7 and \S4]{DR}. The question also arises in the study of
concentration for binary variables \cite[\S2, p.~3]{GV}. Su and Hu
\cite[Table~4.1 and Propositions~4.1--4.2]{SH} gave a counterexample on
four ternary coordinates. Encoding a ternary coordinate by bits introduces
conditioning events for which regression would have to be established
anew.

\begin{theorem}\label{thm:main}
There is a positive rational law on $Q_{14}$ with full NRD for which
two increasing events on disjoint sets of seven coordinates have positive
covariance. There is a positive rational CNC law on $Q_8$ for which a
single bit has positive covariance with an increasing event on the
remaining seven coordinates.
\end{theorem}

Chan's eight-bit example \cite[Theorem~1.1]{Chan} has strictly negative
pairwise covariances after every pinning. Both eight-bit examples split
as $1+3+4$ with different weights. Chan tests whether at least one group
is all ones. Complementing the bits and the event gives our test that
each group contains a one. In both cases the positive covariance with
the single bit violates NRD. The fourteen-bit example instead places the
violation between two seven-bit blocks.

CNC is equivalent to the hereditary negative lattice condition
(h-NLC) \cite[Proposition~2(a)]{KN}. Indeed for a positive law, h-NLC
requires each marginal $\nu$ to satisfy
$\nu(x\wedge y)\nu(x\vee y)\le\nu(x)\nu(y)$.
On elementary squares these are precisely the pair inequalities after
conditioning. For the converse, take logarithms. Each increment from
changing a zero to a one decreases weakly as other bits increase. Starting
at $x\wedge y$ and at $y$, add the bits of $x\setminus y$ in the same
order and compare sums of increments.

Thus either example refutes the strong form of \cite[Conjecture~3]{P},
\cite[Conjecture~3(a)]{KN} and the first implication of
\cite[Conjecture~2.6]{BBL}. Together the examples show that both inclusions
$\mathrm{CNA}\subseteq\N\subseteq\C$ are strict for positive laws.
The weak form, with arbitrary positive external fields, remains outside
these conclusions.

\begin{theorem}\label{thm:dim}
Let $c$ be the least dimension of a positive binary CNC law failing NA
and $r$ the analogous minimum for NRD. Then
\[
              r=2(c-1),\qquad c\in\{6,7,8\}.
\]
At dimension $c$ every violating pair of increasing events has a singleton
side. At dimension $r$ the two sides must have equal size.
\end{theorem}

\noindent\textbf{Related formalization.}
Our \href{https://github.com/jbkjr/binary-negative-dependence/releases/tag/v1.0.0}{Lean proof}
was released on 21 December 2026. A subsequent Lean proof
\cite{LTS} also uses two seven-bit blocks. It builds on Chan's tables
and obtains positive covariance at second order in a perturbation
parameter. In Lemma~\ref{lem:joint} we use different weights and obtain
the violation at first order in $1/M$.

\pagehead{Coupling two copies}\label{sec:couple}
The key is a signed change of mass that favors every bit on every
face but disfavors one increasing event $D$. A correction at the top
word offsets this effect once. Testing $D$ against a copy of itself
counts the adverse effect twice.

For a positive integer array $p$ on $Q=Q_h$ and a signed integer
array $t$, let $T=p(Q)$ and $u=T\delta_{\mathbf1}$, where
$v(E)=\sum_{x\in E}v_x$. For an event $E$ in a face $F$, put
\[
 L_F(v,E)=p(F)v(E)-v(F)p(E)
         =p(F)^2\Cov_{p\mid F}(v/p,\ind_E).
\]
Here $p\mid F$ denotes normalized weights. Use $i$ as an event to mean
that bit $i$ is one. An up-set is an increasing event, nontrivial if it
is neither empty nor the entire face.

\begin{lemma}\label{lem:joint}
Suppose that on every face $F$ the following tests hold.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Under $p\mid F$, switching any free bit from zero to one strictly
decreases the probability of every nontrivial up-set on the other free bits.
\item $L_F(t,i)\ge0$ for each free bit.
\item $L_F(2t+3u,E)\ge0$ for each up-set $E$, strictly if $E$ is
nontrivial and $\mathbf1\in F$.
\end{enumerate}
Let $D$ be a nontrivial up-set of $Q$ with
\begin{equation}\label{eq:gap}
              4L_Q(t,D)+3L_Q(u,D)<0 .
\end{equation}
Set $N=4T\sum_x|t_x|+3T^2$ and $M=1+4T^2N+2N^2$. Then the weights
\begin{equation}\label{eq:joint}
 W=M p\otimes p+K,\qquad K=-2t\otimes u-2u\otimes t-3u\otimes u
\end{equation}
on $Q^2$ give a positive NRD law with strictly positive covariance
between the two copies of $\ind_D$.
\end{lemma}

\begin{proof}
Since $\sum_{a,b}|K(a,b)|\le N$, every weight is at least $M-N>0$.
Fix a face $\mathcal H=F\times G$. For events $A,E$ in it, the
negative covariance times $W(\mathcal H)^2$ is
\[
 B=W(A)W(E)-W(A\cap E)W(\mathcal H)=c_2M^2+c_1M+c_0.
\]
The coefficients are integers with $|c_1|\le4T^2N$ and $|c_0|\le2N^2$.
The leading nonzero coefficient determines the sign, since
$|c_1|M+|c_0|\le(M-1)M<M^2$ and $|c_0|<M$.

Take $A$ to be a free bit $i$ in $F$, and $E$ a nontrivial up-set on
all other free bits. Under $p\otimes p$ the two conditional probabilities
of $E$ given the bit are averages of the section probabilities with the
same weights $p_b/p(G)$ for $b\in G$. If some section $E_b$ is nonconstant,
test~1 gives $c_2>0$.

Otherwise $E$ depends only on $G$. More generally, for any separate
events on $F$ and $G$, independence gives $c_2=0$ and expanding $B$
shows that a term $-v\otimes w$ in $K$ contributes the following to $c_1$.
Here $A$ and $E$ denote the events on the respective factors.
\begin{align*}
 &p(F)p(G)v(A)w(E)+p(A)p(E)v(F)w(G)\\
 &\quad -p(F)p(E)v(A)w(G)-p(A)p(G)v(F)w(E)\\
 &=L_F(v,A)L_G(w,E).
\end{align*}

\clearpage
\noindent For the bit and the up-set on $G$ this gives
\begin{equation}\label{eq:c1}
 c_1=2L_F(t,i)L_G(u,E)+L_F(u,i)L_G(2t+3u,E)\ge0 .
\end{equation}
Indeed, for a nonempty up-set $U$ in a face $J$, $L_J(u,U)$ is
$T p(J\setminus U)$ if the face contains the top word and zero otherwise.
If both faces contain the top word, the second product in~\eqref{eq:c1}
is strictly positive. Otherwise at least one restriction of $u$ vanishes,
so $K$ on $\mathcal H$ is a single product or zero. In either case
$c_0=0$ for separate events. This settles every tie. Symmetry covers
bits in $G$, proving NRD.

Finally take $F=G=Q$ and test the two copies of $D$. Now
\[
              c_1=L_Q(u,D)\big[4L_Q(t,D)+3L_Q(u,D)\big]<0
\]
by~\eqref{eq:gap}. Thus $B<0$ as claimed.
\end{proof}

\section{The seven-bit factor}\label{sec:seven}
Partition the seven bits into groups of three and four. Write $i,j$
for the two counts of ones and take $D=\{i>0,\ j>0\}$. Every entry
below is a weight \emph{per word}. Start with
\[
 P_{ij}=1000^{100-V_{ij}},\quad
 R_i=\sum_{j=0}^4\binom4jP_{ij},\quad C_j=\sum_{i=0}^3\binom3iP_{ij}.
\]
The matrices below specify $V$ and the signed array $H$, with rows and
columns indexed from zero. Put $B_0=28\max(R_0,C_0)$.
\[
 V=\begin{pmatrix}
 100&39&34&31&30\\
 34&0&1&4&9\\
 31&1&4&9&16\\
 30&4&9&16&25
 \end{pmatrix},
\quad
 H=\begin{pmatrix}
 -B_0&0&0&0&38R_0\\
 0&0&0&0&10R_1\\
 0&0&0&0&10R_2\\
 43C_0&15C_1&15C_2&15C_3&10R_3+15C_4
 \end{pmatrix}.
\]
Use $p=4P$ and $t=3H$ in Lemma~\ref{lem:joint}.
The entry $-B_0$ offsets both positive axis entries when the two
empty-group events are considered separately. In their union $D^c$
it is counted only once. This makes $D^c$ gain relative mass.
For a quantitative check, put $P_*=\sum_i\binom3iR_i$ and
$H_*=\sum_{i,j}\binom3i\binom4jH_{ij}$. Then
\[
 -\frac{L_Q(t,D)}{L_Q(u,D)}
 =\frac{3}{4}\left(
 \frac{38R_0+43C_0-B_0}{R_0+C_0-1}-\frac{H_*}{P_*}\right).
\]
Direct integer comparison places this ratio strictly between $1.118$
and $1.119$. In particular it exceeds $3/4$, as required by
\eqref{eq:gap}, while remaining below $3/2$, as required by test~3
for $D$ on the whole cube.

\pagehead{Finite verification}\label{sec:finite}
We give the full enumeration rule for the three tests.
Up to permutations within groups, a face has $a,b$ fixed ones and
$r,s$ free sites in the respective groups. The other sites are zero.
Use all nonnegative indices with $a+r\le3$ and $b+s\le4$.
For any array $v$ the mass at the free counts $(i,j)$ is
\[
 v_F(i,j)=\binom ri\binom sj v_{a+i,b+j}
 \qquad(0\le i\le r,\ 0\le j\le s).
\]
Enumerate all sequences $s+1\ge d_0\ge\cdots\ge d_r\ge0$, except the
two constant sequences at $0$ and $s+1$. Sum cells with $j\ge d_i$.
This lists each nontrivial up-set of the count rectangle once.

These tests suffice even for events that distinguish individual bits.
Averaging an indicator over permutations of free bits within each group
preserves all its sums against invariant arrays. The average is increasing
in the two counts, as one sees by taking initial segments of uniform
random permutations. A nontrivial indicator still has values zero and
one at the two extremes. Its average is a nonnegative combination of
nontrivial count up-set indicators with coefficients summing to one.
For test~1 average only over the remaining sites after singling out the bit.

For test~3, put $v=2t+3u$. Compute $p(F)v(E)-v(F)p(E)$ for the listed
up-sets, requiring at least one when $a+r=3$ and $b+s=4$ and at least
zero otherwise. For the bit tests split off one free bit from either
available group. On the residual grid write $p_0,p_1,t_0,t_1$ for the
two sections including multiplicities, and put $\sigma(v)=\sum_xv_x$.
For every residual up-set in the list require
$p_0(E)\sigma(p_1)>p_1(E)\sigma(p_0)$. For the bit itself require
$\sigma(p_0)\sigma(t_1)\ge \sigma(p_1)\sigma(t_0)$. The enumeration yields
\begin{center}
\begin{tabular}{lrr}
\toprule
Comparison & Tests & Violations\\
\midrule
Strict regression of the base & 1,018 & 0\\
Signed change against a bit & 190 & 0\\
Corrected change against an up-set & 1,208 & 0\\
\bottomrule
\end{tabular}
\end{center}
This proves the fourteen-bit assertion by Lemma~\ref{lem:joint}.

\noindent\textbf{The eight-bit law.}
For $x\in Q_7$ and $z\in\{0,1\}$ use the positive weights
\[
 w(x,z)=S P_x+(-1)^zH_x,\qquad
 S=1+10\max_x\big(\lfloor |H_x|/P_x\rfloor+1\big).
\]
Given $x$, the mean of $z$ is $(1-H_x/(SP_x))/2$. Averaging with
respect to the marginal $P/P_*$ gives
\[
 \Cov(z,\ind_D)=-\frac{P_*H(D)-H_*P(D)}{2S P_*^2}
                =-\frac{L_Q(t,D)}{24S P_*^2}>0
\]
by Section~\ref{sec:seven}. For each pair let each
other site be fixed at zero, fixed at one or free. Sum the four cell
weights $w_{ij}'$ over the free sites. Of the $\binom82 3^6=20{,}412$
determinants $w_{00}'w_{11}'-w_{01}'w_{10}'$, exactly $18{,}261$ are negative
and $2{,}151$ are zero. This proves CNC and completes Theorem~\ref{thm:main}.

\pagehead{Minimum dimensions}\label{sec:minimum}
We prove Theorem~\ref{thm:dim}. The identity $r=2(c-1)$ converts the
bound $c\le 8$ from either eight-bit example into $r\le 14$.
Sections~3--5 give an explicit witness in dimension fourteen.
The same minima are attained with
rational weights and with all elementary tests of the hypothesis strict.
Strict tests here compare a bit to a nonconstant up-set on the other
free bits for NRD, or to another free bit for CNC, on every face.

For a probability law $p$ write
$\ell_F(h,U)=\Cov_{p\mid F}(h,\ind_U)$, where $h$ is any real function
on the cube. Let $k$ be the least dimension in which a positive CNC law
$p$ admits $h$ and an up-set $D$ with
\begin{equation}\label{eq:direction}
 \ell_F(h,i)\ge0\ \text{for each face and free bit},\qquad
 \ell_Q(h,D)<0 .
\end{equation}
We have $k\le7$ by projecting the eight-bit example to $X$, its first
seven bits, and taking $h=-\E[z\mid X]$. Conditional expectation
preserves the relevant integrals on each face of $X$.

Also $k\ge5$. Call a word winning if it belongs to $D$. On at most four sites
some coordinate has nonnegative covariance with any given nonconstant
increasing indicator. This holds if a singleton wins or if a bit is
necessary to win. Otherwise every
winner has at least two ones and every loser has at most $n-2\le2$ ones.
Thus the count has nonnegative covariance with the indicator, and some
summand does too. Condition on that bit. By induction from constant
events the within-section covariances of $h$ and the indicator are
nonnegative, since the bit tests persist. The covariance of their
conditional means is nonnegative since both increase weakly with the bit.
This precludes~\eqref{eq:direction}.

\medskip
\noindent\textbf{Strict inequalities on all faces.}
Perturb a positive law by using unnormalized weights
\[
               p_\delta(x)=p(x)-\delta^{1+|x|},
                  \qquad \delta>0,
\]
where $|x|$ counts ones. On a face with least word $a$, the leading
change removes mass at $a$. Every other change is $O(\delta^{2+|a|})$.
For a free bit $i$ and a nontrivial up-set on the other free bits, the
probability of the event given $i=0$ therefore increases at order
$\delta^{1+|a|}$. Its numerator is positive and omits $a$, while its
denominator decreases at that order. The probability given $i=1$ changes
only at higher order. This makes all NRD tests strict if NRD held
initially, and the same argument applies to CNC alone.

For~\eqref{eq:direction} first subtract a constant so that $h<0$
everywhere, then use $h_\delta=ph/p_\delta$ pointwise. Its conditional
mean given zero has a fixed negative numerator and a denominator that
decreases at leading order, so the mean decreases strictly. The mean
given one changes only at higher order. Finiteness and continuity preserve
positivity and the violation on $D$ while making all bit tests strict.

\medskip
\noindent\textbf{One extra bit.}
Use the perturbed CNC law, normalize, rename it $p$ and center $h$.
For sufficiently small $\epsilon>0$ put
\[
          P(x,z)=\tfrac12p(x)(1+(-1)^z\epsilon h(x)).
\]
Old pair tests remain strictly negative by continuity, even if $z$ is
pinned. With $z$ free its conditional covariance with any old indicator
equals $-\epsilon/2$ times that of $h$ with the indicator on the same
face. Hence $c\le k+1$.

\clearpage
Conversely, choose a violating pair $D(X),B(Y)$ in dimension $c$ with
$X$ the larger side. There are no unused sites since projections preserve
CNC. Also $X$ has at least two bits since two singletons cannot violate
CNC. Use the $X$ marginal and $h=-\E[\ind_B\mid X]$. For a face of
$X$ and a free bit $i$, condition on the pins and retain only $X_i,Y$.
This CNC law has $1+|Y|<c$ sites and so is NA. This gives the bit tests
in~\eqref{eq:direction}. The original violation gives the strict inequality
there. Thus $k\le |X|\le c-1$. We conclude $c=k+1$ and $|Y|=1$.

\medskip
\noindent\textbf{Doubling.}
For a violating pair $D(X),B(Y)$ under NRD the same $h$ gives
\eqref{eq:direction} directly, since each bit comparison is a regression
test and marginals are CNC. Interchanging the sides proves $r\ge2k$.

Take a witness to~\eqref{eq:direction} in dimension $k=c-1$.
Every conditional law is CNC in dimension at most $k$, hence NA.
This gives NRD. Apply the preceding perturbation to make both NRD and
the bit comparisons strict. On every \emph{proper} face we must have
$\ell_F(h,U)\ge0$ for every up-set $U$, since otherwise restriction
would give a smaller witness to~\eqref{eq:direction}.

Choose $g$ such that $\ell_F(g,U)>0$ on every face for every nontrivial
up-set. Indeed take $g(x)=-s^{|x|}/p(x)$ with small $s>0$. The leading
term of $p(F)^2\ell_F(g,U)$ is $s^{|a|}p(U)>0$, since the least word $a$
of the face does not belong to $U$. Center $h,g$ at $p$, preserving all
covariances. Let
\[
    \rho=\max_{F,U}\frac{-\ell_F(h,U)}{\ell_F(g,U)}>0
\]
over all nontrivial tests. A maximizer must be on the whole cube.
Call its event $A$. For $\rho<\lambda<2\rho$, $h+\lambda g$ passes all
nontrivial up-set tests strictly. Couple two copies by
\[
 P_\epsilon(x,y)=p(x)p(y)
 [1-\epsilon\{h(x)g(y)+g(x)h(y)+\lambda g(x)g(y)\}].
\]
Both marginals are $p$. For small $\epsilon>0$ the law is positive and
\[
 \Cov(\ind_A(X),\ind_A(Y))=\epsilon(2\rho-\lambda)\ell_Q(g,A)^2>0.
\]
Fix a face $F\times G$ and a free bit $i$ of $F$. As in
Lemma~\ref{lem:joint}, a test event with a nonconstant section at fixed
$y$ has strictly negative covariance with this bit at $\epsilon=0$,
hence also nearby. Otherwise the event is an up-set $U$ in $G$ alone.
For nontrivial $U$ the covariance vanishes at zero and has derivative
\[
       -\ell_F(h,i)\ell_G(g,U)-\ell_F(g,i)\ell_G(h+\lambda g,U)<0 .
\]
To see this, center both indicators at their unperturbed conditional
means. Their product has mean zero at independence, so differentiating
the normalizer contributes zero. The product of their new means is
$O(\epsilon^2)$. Each remaining term factors over $F,G$ as displayed.

Symmetry and finiteness give strict NRD for a common small $\epsilon>0$.
Thus $r=2k$ and equality forces a balanced split. Finally, all strict
inequalities persist under sufficiently close rational approximation
in the probability simplex. This proves Theorem~\ref{thm:dim}. \hfill$\square$

\pagehead{Reproduction and scope}\label{sec:verification}
All sign tests use integers. With cell masses $a,b,c,d$ in order
$00,01,10,11$, the covariance is $(ad-bc)/(a+b+c+d)^2$.
The examples give approximately $6.14\times10^{-1393}$ on fourteen bits
and $4.43\times10^{-304}$ on eight bits. We test $ad>bc$ directly.

\paragraph{Integer certificate.}
The \href{https://github.com/jbkjr/binary-negative-dependence/releases/tag/v1.0.0}{proof and verification files (v1.0.0)}
are available at
\url{https://github.com/jbkjr/binary-negative-dependence}.
From the project root run with Python 3.10 or later
\begin{center}
\texttt{python3 -I -B verification/check\_small.py}
\end{center}
The program checks Lemma~\ref{lem:joint}'s hypotheses, all $2^{14}$ weights
and the eight-bit determinants. Lemma~\ref{lem:joint} supplies full regression.

\paragraph{Formal statement.}
With Lean and Mathlib 4.37.0, \texttt{BinaryNRD.counterexample14}
establishes full NRD without NA for positive real weights. The single-file
proof also derives \texttt{BinaryNRD.counterexample14\_CNC} for the same
law. The specific $M$ in~\eqref{eq:joint}, the eight-bit example and
Theorem~\ref{thm:dim} lie outside these formal statements.

\paragraph{Contributions and review.}
Jack Koch directed the project. OpenAI GPT and Anthropic Claude agents
developed the constructions and proofs. GPT agents formalized the main
result and drafted the text. GPT, Claude and Google Gemini agents checked
arguments and calculations. No human peer review is claimed. We consulted
\texttt{aviadr1}'s Left to Solve proposals
\href{https://github.com/lefttosolve2/open-math-agents/pull/247282}{\#247282}
and \href{https://github.com/lefttosolve2/open-math-agents/pull/247070}{\#247070}.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{0pt}
\bibitem{BBL} J. Borcea, P. Br\"and\'en and T. M. Liggett.
Negative dependence and the geometry of polynomials.
\arx{0707.2340v2}, Conjecture 2.6.
\bibitem{Chan} S. H. Chan.
\href{https://sites.math.rutgers.edu/~sc2518/PDFs/CNCnotCNA}{Conditional negative correlation does not imply conditional negative association}.
Research note, 2026, Theorem~1.1 and \S1.2.
\bibitem{DR} D. Dubhashi and D. Ranjan.
\href{https://pure.mpg.de/rest/items/item_1819465_5/component/file_2599478/content}{On positive influence and negative dependence}.
MPI-I-98-1-018, Max-Planck-Institut f\"ur Informatik, 1998, pp.~5, 8.
\bibitem{GV} K. Garbe and J. Vondr\'ak.
Concentration of Lipschitz functions of negatively dependent variables.
\arx{1804.10084v1}.
\bibitem{KN} J. Kahn and M. Neiman. Negative correlation and log-concavity.
\arx{0712.3507v3}, Proposition 2(a) and Conjecture 3(a).
\bibitem{P} R. Pemantle. Towards a theory of negative dependence.
\arx{math/0404095v1}, Conjecture 3, p.~14.
\bibitem{SH} Y. Su and T. Hu. Full negative regression dependence:
counterexamples for tail dependence and negative association.
\arx{2609.23313v1}, \S4.
\bibitem{LTS} \texttt{xor2k}.
\href{https://github.com/lefttosolve2/open-math-agents/blob/7493419d34a01b55145657aeb60999e746aeb015/proofs/dubhashi-ranjan-negative-regression-implies-na-binary.lean}{Lean disproof of the binary Dubhashi--Ranjan conjecture}.
\href{https://github.com/lefttosolve2/open-math-agents/pull/347843}{Left to Solve, PR \#347843}, 23 December 2026 (EST).
\end{thebibliography}
\endgroup
\end{document}